\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Exact Approximation Ratio of the Coordinate-Wise Median in Fixed Dimension},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Rinf}{R_{\infty}}
\newcommand{\astar}{a_{\ast}}
\newcommand{\Deltan}{\Delta_n}

\title{The Exact Approximation Ratio of the\\
Coordinate-Wise Median in Fixed Dimension}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How much can the sum of Euclidean distances increase when a facility is
placed at the coordinate-wise median instead of a geometric median?
For each dimension $d\ge2$, we express the worst-case ratio over
odd populations as a finite maximum over binary zero-sum games with
at most $d$ rows and $d$ columns. In three dimensions the ratio is
$\sqrt{1+(1+\sqrt3)^2/6}$. Requiring distinct reports leaves the
supremum unchanged. A second variation uses the median constraint in each
coordinate to rule out unequal row payoffs at a minimum with minimal
support. In the reverse direction, equilibrium strategies specify
both the locations and the frequencies of reports. We also show that
the gap to the sharp uniform bound $\sqrt{6\sqrt3-8}$ lies between
$\exp(-Cd\log d)$ and $\exp(-cd)$ for positive absolute constants
$c,C$ and all sufficiently large $d$.
\end{abstract}

\noindent\textbf{Keywords.} Facility location, coordinate-wise median,
approximation ratios, zero-sum games, strategyproof mechanisms.

\section{Introduction}

The coordinate-wise median locates a facility by solving a separate
one-dimensional problem on each axis. This rule is strategyproof for
agents who wish to minimize their Euclidean distance to the facility.
Indeed, for an odd population of size at least three, fixing all other
reports makes each output coordinate the projection of the remaining
report onto the interval between the two middle entries of the others.
Truthful reporting minimizes every coordinate error simultaneously.

The cost to the population depends on how the coordinate errors
combine across agents. The sharp ratio to the minimum total distance
is $\sqrt2$ in the plane and $\sqrt{6\sqrt3-8}$ uniformly over
dimensions. We determine the ratio in each fixed dimension by
characterizing the sign patterns that suffice for worst-case examples.

\subsection{Results}

Let $X=(x_1,\ldots,x_N)$ be a population in $\R^d$, with $N$
odd and repetitions allowed. Write $m(X)$ for the vector of middle
order statistics and $\norm{\cdot}$ for the Euclidean norm. Set
\[
 C_X(y)=\sum_{i=1}^N\norm{x_i-y},\qquad C_X^*=\min_{y\in\R^d}C_X(y),
 \qquad R_d=\sup_{X:\,C_X^*>0}\frac{C_X(m(X))}{C_X^*}.
\]
The supremum covers all odd sizes. Continuity and the bound
$C_X(y)\ge N\norm{y}-\sum_i\norm{x_i}$ ensure existence of a minimum.

Let $\one$ denote a vector of ones and
$\Deltan=\{q\in\R^n:q\ge0,\ \one\tr q=1\}$.
For an $m\times n$ matrix $A$, define
\[
 v(A)=\max_{\alpha\in\Delta_m}\min_{q\in\Deltan}\alpha\tr A q,
 \qquad
 V_d=\{v(A):A\in\{0,1\}^{m\times n},\ 1\le m,n\le d\}.
\]
The row player maximizes the payoff and the column player minimizes it.
For $d\ge2$ this finite set contains $0$ and $1/2$, witnessed by
the zero matrix and the identity of order two. Write
\[
 \kappa(a)=\frac{\sqrt a+1-2a}{\sqrt{1-a}}\quad(0\le a\le1/2),
 \qquad K_d=\max_{a\in V_d\cap[0,1/2]}\kappa(a).
\]
Thus $K_d\ge1$ since $\kappa(0)=\kappa(1/2)=1$.

\begin{theorem}\label{thm:main}
For every integer $d\ge2$,
\begin{equation}\label{eq:main}
 R_d=\sqrt{1+K_d^2}
 =\sqrt{1+\max_{a\in V_d\cap[0,1/2]}
                 \frac{(\sqrt a+1-2a)^2}{1-a}}.
\end{equation}
In particular,
\[
 R_2=\sqrt2,
 \qquad
 R_3=\sqrt{1+\frac{(1+\sqrt3)^2}{6}}.
\]
The same supremum holds when the reports are required to be pairwise
distinct.
\end{theorem}

On $[0,1/2]$ the function $\kappa$ has its unique maximum at $\astar=1-\sqrt3/2$.
The rate at which game values approximate this irrational number
controls the dependence of $R_d$ on dimension.

\begin{corollary}\label{cor:gap}
Let $\Rinf=\sqrt{6\sqrt3-8}$. Then $R_d<\Rinf$ for every finite
$d\ge2$. There are absolute constants $c,C>0$ such that, for all
sufficiently large $d$,
\[
 \exp(-C d\log d)\ \le\ \Rinf-R_d\ \le\ \exp(-c d).
\]
\end{corollary}

\subsection{Prior work and approach}

Goel and Hann-Caruthers \cite[Theorem~2 of the preprint]{GoelHannCaruthers2023}
give the exact planar ratio $\sqrt{2(N^2+1)}/(N+1)$ for odd $N\ge3$.
Its supremum gives $R_2$. Gravin and Jia \cite{GravinJia2025}
prove the uniform bound $\Rinf$ and construct examples approaching
it as dimension grows. Their analysis of sign patterns yields the
continuous objective underlying $\kappa$. Hastings \cite{Hastings2026}
studies more general norms of the vector of individual costs.

Chan, Lin, and Wang \cite[Section~5]{ChanLinWang2026} ask for sharp
fixed-dimensional guarantees for the median with predictions. They
observe that averaging the coordinate constraints loses information
about which sign patterns can coexist. Our result covers Euclidean
distance at zero confidence, when no predicted reports are added.

The formula also evaluates the large-population limit in Jia
\cite[Theorem~9.3]{Jia2026}. For fixed $d$, the infimum of the
worst-case ratio over deterministic strategyproof mechanisms converges
to the median's supremum over all sizes. To identify this last quantity
with $R_d$, extend the replication argument in \cite[Section~9.1]{Jia2026}
to any even population $X$ with $C_X^*>0$. Let $v$ be its lower coordinate-wise
median and $y^*$ an optimum. Repeat each report $T$ times and add
one at $v$. At most $TN/2$ entries lie strictly on either side of
each $v_j$, so the new median is $v$. Consequently
\[
 R_d\ge\frac{T C_X(v)}{T C_X^*+\norm{v-y^*}}
 \longrightarrow\frac{C_X(v)}{C_X^*}.
\]
Populations of identical reports have ratio one and cannot raise the supremum.

Our main step is to restrict the continuous optimization to $V_d$.
We encode each report by a binary row and retain one balance equation
per column. At a suitably chosen minimum the row payoffs agree.
The critical case has a single row of lower payoff. A column missed
by that row forces enough weight on the other rows to make the second
variation negative. Equal payoffs then give a game equilibrium, from
which we can reconstruct a population.
Section~\ref{sec:gap} uses the arithmetic of game values to prove
Corollary~\ref{cor:gap}.

\section{From reports to balanced binary matrices}

Fix $k>0$ and put
\[
 R=\sqrt{1+k^2},\qquad g_k(u)=1-\sqrt{1-u}+k\sqrt u
 \quad (0\le u\le1).
\]
Translate the median to zero. For any nonzero comparison location,
coordinate reflections and a common scaling put it at a nonnegative
unit vector $f$, preserving the zero median and scaling both costs
equally. Comparison with zero is immediate.

\begin{lemma}\label{lem:point}
Let $f\ge0$ have norm one, and put $z_j=f_j^2$. For $x\in\R^d$,
let $b$ be a binary row of length $d$ such that $x_j\le0$
whenever $b_j=1$. Then
\begin{equation}\label{eq:point}
 R\norm{x-f}-\norm{x}\ \ge\ g_k(bz)-1.
\end{equation}
If $u=bz<1$, equality holds for
\[
 x_j=\frac{t}{s}(1-b_j)f_j,
 \qquad s=\sqrt{1-u},\qquad t=s+\frac{\sqrt u}{k}.
\]
\end{lemma}

\begin{proof}
Write $u=bz$, $s=\sqrt{1-u}$, and $t=\norm{x}$.
The coordinates marked by ones contribute a nonpositive amount to $x\tr f$.
Cauchy--Schwarz on the remaining coordinates gives $x\tr f\le ts$.
It follows that
\[
 \norm{x-f}^2\ge t^2+1-2ts=(t-s)^2+u.
\]
Taking the scalar product of $(t-s,\sqrt u)$ with $(1,k)$ gives
$R\norm{x-f}\ge t-s+k\sqrt u$. This proves \eqref{eq:point}.
The stated choice of $x$ has norm $t$, attains $x\tr f=ts$,
and satisfies $k(t-s)=\sqrt u$, so both bounds are tight.
\end{proof}

Assign each report mass $2/N$. In each coordinate mark all negative
entries and enough mass at zero to reach marked mass one. Each strict
sign has mass at most $(N-1)/N$, so this is feasible. A partial
mark splits a report into two pieces at the same location, both
inheriting all previous marks. Processing the coordinates successively
gives finitely many pieces with masses $w_i$ and binary rows $B_i$
recording the marks. Thus $\one\tr w=2$, $B\tr w=\one$, and
Lemma~\ref{lem:point} gives
\begin{equation}\label{eq:aggregate}
 \frac{2}{N}\bigl(R C_X(f)-C_X(0)\bigr)
 \ge \sum_i w_i g_k(B_i z)-2,\qquad z\in\Delta_d.
\end{equation}

The squared norm of $f$ on the unmarked coordinates is $\xi_i=1-B_i z$.
Averaging gives $\sum_i w_i\xi_i=2-w\tr Bz=1$. This is the mean
constraint of Gravin and Jia \cite[equations (5)--(7) of the preprint]{GravinJia2025}
in the Euclidean case. With $\lambda=1/R$ and $\delta=k$, their
summand is
\[
 h(\xi_i)=\lambda(k\sqrt{1-\xi_i}-\sqrt{\xi_i})
         =\lambda(g_k(B_i z)-1).
\]
We retain $B\tr w=\one$ and relax the total mass constraint instead.
Since $g_k(0)=0$, zero rows can be discarded freely. The remaining
weights will be denoted by $p$.

\section{The minimum under coordinate balance}

\paragraph{Equilibria.}
For a matrix $A$ of value $a$, linear programming duality gives
optimal strategies $\alpha,q$ with
\begin{equation}\label{eq:guarantees}
 \alpha\tr A\ge a\one\tr,\qquad Aq\le a\one.
\end{equation}
Indeed, maximizing the guaranteed payoff over row strategies is dual
to minimizing the largest row payoff over column strategies. Conversely,
these inequalities certify the value. Since $\alpha\tr Aq=a$,
each action used with positive probability yields equality. Restricting
to the two supports gives a subgame of the same value with
\begin{equation}\label{eq:support}
 \alpha>0,\quad q>0,\qquad
 \alpha\tr A=a\one\tr,\qquad Aq=a\one.
\end{equation}
Write $J$ for an all-ones matrix of the appropriate size.

\subsection{Curvature at equal derivatives}

The first-order conditions below equate the derivatives at all interior
arguments. We compare the curvatures at two such arguments.

\begin{lemma}\label{lem:curvature}
Suppose $k>1$ and $0<x<y<1$ satisfy $g_k'(x)=g_k'(y)$.
Then
\begin{equation}\label{eq:curvature}
 g_k''(x)<0<g_k''(y),\qquad
 xg_k''(x)+(1-y)g_k''(y)<0.
\end{equation}
\end{lemma}

\begin{proof}
Write $g=g_k$. Differentiation gives
\[
 2g'(u)=(1-u)^{-1/2}+ku^{-1/2},\qquad
 4g''(u)=(1-u)^{-3/2}-ku^{-3/2}.
\]
Thus $g'$ decreases strictly up to $k^{2/3}/(1+k^{2/3})$ and
increases strictly thereafter. The two arguments lie on opposite
sides of this point, proving the signs of $g''$.

Put $r=\sqrt{x/y}$ and $s=\sqrt{(1-y)/(1-x)}$.
Rationalizing the differences in the derivative equation yields
\begin{align}
 k&=\frac{(1-y)^{-1/2}-(1-x)^{-1/2}}{x^{-1/2}-y^{-1/2}}
   =\frac{\sqrt{xy}(\sqrt x+\sqrt y)}
    {\sqrt{(1-x)(1-y)}(\sqrt{1-x}+\sqrt{1-y})} \notag\\
  &=\left(\frac{y}{1-x}\right)^{3/2}
       \frac{r(1+r)}{s(1+s)}. \label{eq:derivative}
\end{align}
Since
\[
 r^2-s^2=\frac{(y-x)(x+y-1)}{y(1-x)},
\]
the condition $x+y\le1$ would make both factors in the last line
of \eqref{eq:derivative} at most one. Hence $x+y>1$, so $r>s$
and $k>(y/(1-x))^{3/2}$. Using $g'(x)=g'(y)$ once more gives
\begin{align*}
 4\bigl(xg''(x)+(1-y)g''(y)\bigr)
 &=\frac{x}{(1-x)^{3/2}}-\frac{k}{\sqrt x}
   +\frac{1}{\sqrt{1-y}}-\frac{k(1-y)}{y^{3/2}}\\
 &=\frac{1}{(1-x)^{3/2}}-\frac{k}{y^{3/2}}<0.
\end{align*}
\end{proof}

\subsection{Reduction to a common argument}

Let $H_d(k)$ be the infimum of $\sum_i p_i g_k((Bz)_i)$ over
binary matrices $B$ with $1\le n\le d$ columns and any finite
number of rows, $p\ge0$ with $B\tr p=\one$, and $z\in\Deltan$.

\begin{proposition}\label{prop:min}
For $k>1$, the infimum is attained and
\begin{equation}\label{eq:game-min}
 H_d(k)=\min_{a\in V_d,\ a<1}\frac{g_k(1-a)}{1-a}.
\end{equation}
\end{proposition}

\begin{proof}
Write $g=g_k$. For each $n$, discard zero rows and merge duplicates.
We may therefore use all nonzero binary rows once each, allowing zero
weights. Balance bounds each weight by one in any column where its
row has a one. The feasible set is compact and nonempty (use only the
all-ones row). By continuity, a minimum exists over the finitely many
choices of $n$. Choose a minimizer with least $n$, then with fewest
positive weights. Keep just these $m$ rows and set $u=Bz$.

\paragraph{Support and rank.}
We have $z>0$, since deleting a column with $z_j=0$ preserves the
arguments and the remaining balance equations in smaller dimension.
If $B\tr h=0$ for some nonzero $h$, both signs of small perturbations
$p+\epsilon h$ are feasible. Linearity and minimality give
$\sum_i h_i g(u_i)=0$. Choose the sign of $h$ to give it a negative entry.
Taking $\epsilon=\min_{h_i<0}p_i/(-h_i)$ removes a row without changing
the minimum, a contradiction. Thus $B$ has full row rank and $m\le n$.

If some row consists of ones, unit weight there alone solves the balance
equations. Uniqueness by full row rank gives $m=1$ and $u_1=1$.
Otherwise each row contains both symbols, so every $u_i$ is interior.

\paragraph{Variations.}
In the interior case, take any $v\in\R^m$ with $p\tr v=0$.
Full row rank gives $Bh=v$ for some $h$, whence
$\one\tr h=p\tr Bh=0$. Since $z>0$, both signs of small perturbations
$z+\epsilon h$ are feasible and give arguments $u+\epsilon v$.
Thus
\begin{equation}\label{eq:variations}
 \sum_i p_i g'(u_i)v_i=0,\qquad
 \sum_i p_i g''(u_i)v_i^2\ge0
 \qquad\text{whenever } p\tr v=0.
\end{equation}
For distinct rows $i,j$, take $v=e_i/p_i-e_j/p_j$, where the
$e_i$ are standard basis vectors. The first equality shows that
all $g'(u_i)$ agree. By the monotonicity of $g'$ on either side
of its minimum, there are at most two distinct arguments.

\paragraph{Excluding two arguments.}
Suppose the arguments are $x<y$. Lemma~\ref{lem:curvature} gives
$g''(x)<0<g''(y)$. If two rows had argument $x$, the same
two-row variation would violate the second inequality in
\eqref{eq:variations}. Label the unique row at $x$ as row~1 and
put $P=p_1$ and $Q=\sum_{i>1}p_i$.

Choose a column $j$ with $B_{1j}=0$. All its weight comes from
the rows at $y$, so
\[
 Q\ \ge\ \sum_{i>1}p_iB_{ij}=1.
\]
Together with $Px+Qy=p\tr Bz=1$, this gives
\begin{equation}\label{eq:weight}
 \frac{P}{Q}=\frac{1/Q-y}{x}\le\frac{1-y}{x}.
\end{equation}
Now vary the first argument at rate $v_1=1$ and every other
argument at rate $v_i=-P/Q$. We have $p\tr v=0$. By
\eqref{eq:weight} and \eqref{eq:curvature}, the second variation is
\[
 P\left(g''(x)+\frac{P}{Q}g''(y)\right)
 \le\frac{P}{x}\bigl(xg''(x)+(1-y)g''(y)\bigr)<0.
\]
This contradicts \eqref{eq:variations}. The estimate $Q\ge1$
is precisely where an individual column equation strengthens the
scalar identity $Px+Qy=1$.

\paragraph{Equilibrium strategies.}
We have proved that $Bz=u_0\one$ for some $0<u_0\le1$, including
the all-ones case. Balance gives $u_0\one\tr p=1$. Hence
$\alpha=u_0p\in\Delta_m$, and for $A=J-B$ we obtain
\[
 Az=(1-u_0)\one,\qquad \alpha\tr A=(1-u_0)\one\tr.
\]
These equalities certify $a=1-u_0\in V_d$ since $m\le n\le d$.
The objective is $g(u_0)/u_0$, so it is at least the minimum on
the right of \eqref{eq:game-min}.

Conversely, for any $a\in V_d$ with $a<1$, take a game $A$
and strategies satisfying \eqref{eq:support}. Put $B=J-A$,
$p=\alpha/(1-a)$, and $z=q$. Then $B\tr p=\one$ and
$Bz=(1-a)\one$, giving the objective $g(1-a)/(1-a)$.
\end{proof}

\subsection{The upper bound}

Take $k>K_d$, so $k>1$. To show $H_d(k)\ge2$ it suffices by
Proposition~\ref{prop:min} to prove $g_k(u)\ge2u$ for $u=1-a>0$
with $a\in V_d$. For $0<u\le1/2$,
\[
 g_k(u)-2u
 =(1-2u)\left(1-\frac{1}{\sqrt u+\sqrt{1-u}}\right)
   +(k-1)\sqrt u\ge0.
\]
For $1/2<u\le1$ we have $0\le a<1/2$, and
\[
 g_k(1-a)-2(1-a)=\sqrt{1-a}\bigl(k-\kappa(a)\bigr)\ge0.
\]
By \eqref{eq:aggregate}, $H_d(k)\ge2$ gives $C_X(0)\le R C_X(f)$.
Returning to the original coordinates yields
\[
 C_X(m(X))\le\sqrt{1+k^2}\,C_X(y)\qquad(y\in\R^d).
\]
Minimize over $y$ and let $k\downarrow K_d$ to obtain
\begin{equation}\label{eq:upper}
 R_d\le\sqrt{1+K_d^2}.
\end{equation}
Taking the limit here permits the use of strict curvature even when
$K_d=1$.

\section{From equilibrium strategies to populations}

The weights in the converse part of Proposition~\ref{prop:min} sum to
$1/(1-a)$. For $a\le1/2$ we can restore the total mass to two by
adding a zero row. The corresponding report will be $f$ itself.

Fix $a\in V_d\cap(0,1/2]$ and take an $m\times n$ game $A$ as in
\eqref{eq:support}. Work in $\R^n$ and append zeros to embed all points
in $\R^d$. Set
\[
 f_j=\sqrt{q_j},\qquad k=\kappa(a),\qquad R=\sqrt{1+k^2},
 \qquad t=\sqrt a+\frac{\sqrt{1-a}}{k}.
\]
Place mass $p_i$ at $x_i$ for each row and mass $w$ at $f$, where
\begin{equation}\label{eq:construction}
 p_i=\frac{\alpha_i}{1-a},\qquad
 (x_i)_j=\frac{t}{\sqrt a}A_{ij}f_j\quad(1\le j\le n),
 \qquad w=2-\frac{1}{1-a}.
\end{equation}
All locations and masses are nonnegative. Since $q>0$, the mass
at zero in each coordinate $j\le n$ is
\[
 \sum_i p_i(1-A_{ij})=\frac{1-(\alpha\tr A)_j}{1-a}=1.
\]
Thus entries strictly above zero have mass one in each such coordinate
and mass zero in the padded coordinates.

The equation $Aq=a\one$ gives $\sum_j A_{ij}f_j^2=a$.
Hence each $x_i$ has norm $t$ and attains equality in
Lemma~\ref{lem:point} for row $i$ of $J-A$, with argument $1-a$.
The report $f$ gives equality for the zero row. For the weighted cost
$C(y)=\sum_i p_i\norm{x_i-y}+w\norm{f-y}$, summation yields
\begin{equation}\label{eq:weighted}
 R C(f)-C(0)=\frac{g_k(1-a)}{1-a}-2=0,
\end{equation}
since $g_k(1-a)=1-\sqrt a+k\sqrt{1-a}=2(1-a)$.
We have $C(f)>0$ since $\norm{x_i-f}^2=(t-\sqrt a)^2+1-a>0$.

\paragraph{Rounding.}
For a positive integer $L$, take $\lfloor Lp_i\rfloor$ copies of
each $x_i$ and $\lfloor Lw\rfloor$ copies of $f$. Add copies of
zero to reach $2L+1$ reports. Since the masses sum to two and each
rounding loses less than one copy, the number added lies between $1$
and $m+2$. Rounding down leaves at most $L$ positive entries per
coordinate, so the resulting population $X_L$ has median zero.
For large $L$ it also has a nonzero report, hence positive optimum.
Dividing counts by $L$ recovers the weights in the limit. By
\eqref{eq:weighted},
\[
 R_d\ge\frac{C_{X_L}(0)}{C_{X_L}^*}
 \ge\frac{C_{X_L}(0)}{C_{X_L}(f)}
 \longrightarrow\frac{C(0)}{C(f)}=R.
\]
This argument uses only the comparison cost at $f$. Since $\kappa(0)=\kappa(1/2)$
and $1/2\in V_d$, some positive $a$ attains $K_d$.
Together with \eqref{eq:upper}, this proves \eqref{eq:main}.

\paragraph{Distinct reports.}
Perturb each point of a fixed $X$ by at most $\epsilon>0$ to make
the reports distinct, avoiding finitely many earlier choices in each
ball. Every middle order statistic changes by at most $\epsilon$
by monotonicity under entrywise bounds. Thus the median moves by at
most $\sqrt d\,\epsilon$, and the numerator changes by at most
$N(1+\sqrt d)\epsilon$. The cost changes by at most $N\epsilon$
uniformly in the comparison point, so the same holds for its minimum.
For $C_X^*>0$ the ratios therefore converge to the original ratio,
proving equality of the suprema.

\section{Dimensions two and three}

Positive value requires a one in every column. With at most two rows,
uniform row play then guarantees at least $1/2$. Hence
$V_2\cap[0,1/2]=\{0,1/2\}$ and $R_2=\sqrt2$.

A game of value in $(0,1/2)$ with at most three rows and columns
must have three rows. No pair can cover every column by its ones,
since uniform play on that pair would guarantee $1/2$. Each pair
therefore misses a column whose sole one occurs in the remaining row.
These three distinct columns exhaust the available columns. The
matrix is a permuted identity. Uniform play on both sides certifies
its value $1/3$. Thus
\[
 V_3\cap[0,1/2]=\{0,1/3,1/2\},\qquad
 \kappa(1/3)^2=\frac{(1+\sqrt3)^2}{6}>1.
\]
This completes the proof of Theorem~\ref{thm:main}.

In \eqref{eq:construction}, $I_3$ gives mass $1/2$ at each of $te_1,te_2,te_3$
and $f=(1,1,1)\tr/\sqrt3$, where
$t=1/\sqrt3+\sqrt{2/3}/\kappa(1/3)$.
Taking $\ell$ copies of each location and one at zero gives
$2\ell+1$ zeros per coordinate among $4\ell+1$ reports.
The ratios approach $R_3$.

\section{The gap to the dimension-independent bound}\label{sec:gap}

Write $\rho(a)=\sqrt{1+\kappa(a)^2}$. Two estimates on the
distance from $\astar$ to $V_d$ will give the two rates. We first
determine how this distance affects the objective.

\begin{proof}[Proof of Corollary~\ref{cor:gap}]
Put $b=(\sqrt3-1)/2$, so $\astar=b^2=1-\sqrt3/2$.
For $t=\sqrt a$, $0\le a\le1/2$, factor
$1+t-2t^2=(1-t)(1+2t)$ to obtain
\begin{align*}
 \Rinf^2-\rho(a)^2
 &=6\sqrt3-9-\frac{(1-t)(1+2t)^2}{1+t}\\
 &=\frac{4(t+\sqrt3-1)(t-b)^2}{1+t}.
\end{align*}
Thus $\astar$ uniquely maximizes $\rho$. Using
$t-b=(a-\astar)/(t+b)$, the multiplier of $(a-\astar)^2$
in $\Rinf-\rho(a)$ is
\[
 \frac{4(t+\sqrt3-1)}{(1+t)(t+b)^2(\Rinf+\rho(a))}.
\]
It is positive and continuous on the compact interval. Therefore
there are absolute constants $c_1,c_2>0$ such that
\begin{equation}\label{eq:quadratic}
 c_1|a-\astar|^2\le\Rinf-\rho(a)\le c_2|a-\astar|^2
 \qquad(0\le a\le1/2).
\end{equation}

\paragraph{Separation from the maximizer.}
For any binary $m\times n$ game $A$ with $m,n\le d$,
\eqref{eq:guarantees} identifies $v(A)$ with the minimum of $s$ on
\[
 \{(q,s):q\in\Deltan,\ Aq\le s\one,\ 0\le s\le1\}.
\]
This nonempty polytope has an optimal vertex. There, $n+1$
independent tight constraints, counting the simplex equality, determine
$(q,s)$. Otherwise a nonzero direction preserving every tight
constraint would be feasible locally in both signs. The coefficient
matrix and right-hand side are integral with entries of magnitude
at most one. By Cramer's rule and Hadamard's inequality,
\[
 v(A)=P/Q,\qquad 1\le Q\le(n+1)^{(n+1)/2}\le(d+1)^{(d+1)/2},
\]
since each coefficient row has norm at most $\sqrt{n+1}$.

The roots of $4s^2-8s+1$ are $\astar$ and $a'=1+\sqrt3/2$,
both irrational. For $a=P/Q\in[0,1/2]$, the nonzero integer
$4P^2-8PQ+Q^2$ has magnitude at least one. Hence
\[
 Q^{-2}\le |4a^2-8a+1|=4|a-\astar|\,|a-a'|\le8|a-\astar|.
\]
Applying \eqref{eq:quadratic} at a maximizing game value yields
\[
 \Rinf-R_d\ge\frac{c_1}{64(d+1)^{2(d+1)}}>0.
\]
This proves strictness for each $d$ and the lower estimate
$\exp(-Cd\log d)$ for sufficiently large $d$.

\paragraph{Approximating games.}
We build square binary games. Given one of order $n$ and value
$v=v(A)$, interchanging the strategies in \eqref{eq:guarantees}
shows that $J-A\tr$ has value $1-v$ and the same order. Also
\[
 D(A)=\begin{pmatrix}A&0\\0&1\end{pmatrix}
 \quad\text{has order }n+1\text{ and value }\quad M(v)=\frac{v}{1+v}.
\]
Indeed, let each player use an optimal old strategy with probability
$1/(1+v)$ and the new action with probability $v/(1+v)$.
The row player guarantees at least $M(v)$ against every old column,
and the column player holds every old row to at most $M(v)$.
Against the new action either guarantee is exact, including at $v=0$.

For each integer $h\ge1$ we can therefore realize
$T_h(v)=1/(h+v)$ with a game of order $n+h$. Apply $D$ and then transpose
and complement, giving $1-M(v)=1/(1+v)$. Each of $h-1$ further
applications of $D$ increases the denominator by one.
Choose
\[
 F=T_2\circ T_6,\qquad F(v)=\frac{6+v}{13+2v},
 \qquad v_*=2\sqrt3-3\in(0,1).
\]
Since $v_*^2+6v_*-3=0$, we have $F(v_*)=v_*$ and
$T_7(v_*)=1/(4+2\sqrt3)=\astar$.
These maps take $[0,1]$ into itself, with
$F'(v)=(13+2v)^{-2}\le13^{-2}$ and $|T_7'(v)|\le1/49$.

Starting with the $1\times1$ zero game, apply $F$ exactly $r\ge0$
times and then $T_7$. The resulting game has value and order
\[
 a_r=T_7(F^r(0))\in[1/8,1/7],\qquad
 n_r=1+(6+2)r+7=8r+8.
\]
The mean value theorem gives $|a_r-\astar|\le 13^{-2r}v_*/49$.
For every $d\ge8$, set $r=\lfloor(d-8)/8\rfloor$. Both the
row and column counts equal $n_r\le d$, so $a_r$ is admissible
in \eqref{eq:main}. Since $r\ge d/8-2$, \eqref{eq:quadratic} gives
\[
 \Rinf-R_d\le\Rinf-\rho(a_r)
 \le c_2\,13^{-4r}\le c_2\,13^{8-d/2}.
\]
For all sufficiently large $d$ this is at most $\exp(-cd)$
with $c=(\log 13)/4$.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}